\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Sharp constants for equivariant reconstruction from two projections},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\HH}{\mathcal H}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Ls}{L_*}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\dist}{dist}

\begin{document}
\title[Reconstruction from two projections]{Sharp constants for equivariant reconstruction from two projections}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 27, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the mathematical arguments, proofs and \LaTeX{} source under the contributor's supervision.
OpenAI Codex developed the planar case, the reduction to equal weights and the first large-dimensional estimates.
Anthropic's Claude wrote the first manuscript, extended the two-projection results to complex Hilbert spaces, proved the leading constant for rules depending only on the mean and reviewed the literature.
OpenAI Codex then checked and revised the arguments, obtained quantitative remainder estimates and extended the lower bound to outputs commuting with the mean.
The proofs have not been independently refereed.}

\begin{abstract}
    We assign a random orthogonal projection to each probability measure on projections in a given class.
    The rule must fix point masses and commute with unitary conjugation at the same random parameter.
    We seek the least Lipschitz constant from the Wasserstein distance between inputs to the expected distance between outputs, using the trace norm throughout.
    For measures supported on at most two rank-one projections in a complex Hilbert space of dimension at least two the constant is exactly $(1-e^{-\pi/4}/2)^{-1}=1.29528\ldots$ and is attained.
    For two projections of rank $r$ the constant is $(2/\pi)\log r+O(\log\log r)$, uniformly in dimensions at least $2r$.
    For all measures on projections in $\C^n$, requiring the output to commute with the input mean gives the optimal constant $\log n+O(\log\log n)$.
    The same estimate holds for rules depending only on that mean.
    Without either restriction the leading coefficient lies between $2/\pi$ and $1$ in the sense of lower and upper limits.
\end{abstract}

\subjclass[2020]{Primary 47A55. Secondary 15A60, 49Q22, 46L51}
\keywords{Orthogonal projections, trace norm, Wasserstein distance, equivariance, Lipschitz constant, spectral projections, discrete Hilbert transform}
\maketitle

\section{Introduction}

Let $\HH$ be a complex Hilbert space.
Given an unordered pair of lines, how can we choose a projection that varies little when the lines move and respects all their unitary symmetries?
For orthogonal lines, a unitary interchanging them rules out selecting one of the two.
We allow any finite rank projection as output, including zero.
The optimal rule for two lines will randomize between their bisector and zero.
The same random parameter must work for all inputs.

We write $\|X\|_1=\Tr|X|$ for the trace norm.
All probability measures below are Radon measures for this norm, and $W_1$ is the Wasserstein distance
$$
    W_1(\mu,\nu)=\inf_\gamma\int\|P-P'\|_1\,d\gamma(P,P'),
$$
where $\gamma$ ranges over the couplings of $\mu$ and $\nu$.
A \emph{profile} is a strongly measurable map from a probability space to the set of finite rank projections with the trace norm, taken up to almost everywhere equality.
Let $\mathcal D$ be a set of probability measures on finite rank projections which is invariant under unitary conjugation and contains $\delta_P$ for every $P$ in the support of a member of $\mathcal D$.
A \emph{rule} $Q$ on $\mathcal D$ assigns to all $\mu\in\mathcal D$ profiles $Q(\mu)$ on one common probability space, and we always require
\begin{equation}\label{eq:rules}
    Q(\delta_P)=P,\qquad Q((\operatorname{Ad}_U)_*\mu)=UQ(\mu)U^*,
\end{equation}
where $\operatorname{Ad}_U(P)=UPU^*$.
The second condition is an equality of profiles for each unitary $U$ and each $\mu\in\mathcal D$.
Thus the same random parameter is used on both sides, and any symmetry of $\mu$ fixes the output almost surely.
Neither the law nor the mean of the input has to be preserved.
We say that $Q$ has constant $L$ if
$$
    \E\|Q(\mu)-Q(\nu)\|_1\le L\,W_1(\mu,\nu)\qquad(\mu,\nu\in\mathcal D).
$$

All logarithms are natural.
For $r\ge1$ let $\Lambda_r(\HH)$ be the infimum of the constants of rules on the set of all probability measures supported on at most two projections of rank $r$.

\begin{theorem}\label{th:lines}
    For every Hilbert space $\HH$ with $\dim\HH\ge2$ we have
    $$
        \Lambda_1(\HH)=\Ls:=\frac{1}{1-\frac12e^{-\pi/4}}=1.29528\ldots,
    $$
    and the infimum is attained.
\end{theorem}

\begin{theorem}\label{th:rank}
    Uniformly over complex Hilbert spaces $\HH$ of dimension at least $2r$,
    $$
        \Lambda_r(\HH)=\frac2\pi\log r+O(\log\log r)\qquad(r\to\infty).
    $$
    The lower bound already holds on the measures $\frac12(\delta_P+\delta_R)$ with $\rank P=\rank R=r$, including $P=R$.
\end{theorem}

For two lines we give an optimal rule, and for large rank we give an asymptotically optimal one.
For equal weights the latter returns a random spectral projection of $P+R$ after modifying the eigenvalues.
For unequal weights a separate random choice accounts for the excess mass of the heavier atom.

In finite dimension $d$ the isometry $P\mapsto 1-P$ on both inputs and outputs gives
$$
    \Lambda_r(\C^d)=\Lambda_{d-r}(\C^d)\qquad(0<r<d).
$$
Thus the sharp constant for hyperplanes is also $\Ls$, and in the large-rank estimate one can replace $r$ by $\min(r,d-r)$ whenever this minimum tends to infinity.

For a probability measure on the projections of $\C^n$ put $A_\mu=\int P\,d\mu$.
A rule \emph{depends only on the mean} if $Q(\mu)=Q(\nu)$ whenever $A_\mu=A_\nu$.
We also consider the weaker requirement
\begin{equation}\label{eq:commute}
    [Q(\mu),A_\mu]=0\quad\text{almost surely for each }\mu .
\end{equation}
Indeed, conjugation by $\exp(iA_\mu)$ fixes the mean, so a rule depending only on the mean must commute with this unitary and hence with $A_\mu$.
Neither condition requires $\E Q(\mu)=A_\mu$.

\begin{theorem}\label{th:mean}
    Consider rules on all probability measures on the projections of $\C^n$.
    \begin{enumerate}
        \item The infimum of the constants under \eqref{eq:commute} is $\log n+O(\log\log n)$ as $n\to\infty$.
        The same estimate holds if the rule is required to depend only on the mean.
        \item The infimum $\Lambda(n)$ of the constants of all rules satisfies
        $$
            \frac2\pi\le\liminf_{n\to\infty}\frac{\Lambda(n)}{\log n}\le\limsup_{n\to\infty}\frac{\Lambda(n)}{\log n}\le1 .
        $$
    \end{enumerate}
\end{theorem}

Thus any improvement of the upper coefficient $1$ in part (2) requires outputs which sometimes fail to commute with the input mean.
The optimal coefficient for unrestricted rules remains unknown.

\subsection*{Relation to earlier work}
Reconstruction rules satisfying \eqref{eq:rules} were studied in \cite{Bo2026} for all measures on projections, in all Schatten norms and in finite von Neumann algebras.
The trace in \cite{Bo2026} is normalized, which does not affect Lipschitz constants.
It is shown there that $\Lambda(n)$ has order $\log n$, without a leading constant, and that the constant is at least $2/\sqrt3=1.1547\ldots$ in every noncommutative case.
The logarithmic lower bound of \cite{Bo2026} uses measures obtained from Gaussian random subspaces.
Theorem \ref{th:rank} shows that two atoms suffice for logarithmic growth, and Theorem \ref{th:lines} improves the lower bound in matrix algebras to the exact constant for two lines.
Theorem 1.2 of \cite{Bo2026} also gives a lower bound asymptotic to $\sqrt{2n}$ for outputs which both commute with the mean and preserve it in expectation.
Theorem \ref{th:mean}(1) determines the leading constant when only commutation is required.
The two sources of the present upper bound for large rank are also in \cite{Bo2026}.
These are the use of spectral gaps in an integral over all thresholds and isotonic regression of shifted eigenvalues, where the contraction property is due to Yang and Barber \cite{YaBa2018}.
The new ingredient is a weight on the thresholds adapted to the difference of two projections, see \eqref{eq:weights}, which gives the sharp constant.

For $\mu=\frac12(\delta_P+\delta_R)$ and $\nu=\frac12(\delta_{P'}+\delta_{R'})$ the distance $W_1(\mu,\nu)$ is half of the cost of the better matching.
Kovalev \cite{Ko2026} studies when symmetric products are absolute Lipschitz retracts for the bottleneck matching metric, which minimizes the maximum of the matched distances.
Another logarithmic estimate occurs for triangular truncation on $n\times n$ matrices equipped with the operator norm.
Its norm is $\frac1\pi\log n+O(1)$, see Wang \cite[Section 5]{Wa2026} for a precise expansion.
We are not aware of earlier work on the constants determined here.

\subsection*{Outline}
Section \ref{sec:weights} reduces the case of two atoms to equal weights in any metric space.
Section \ref{sec:lines} proves Theorem \ref{th:lines}.
Section \ref{sec:upper} contains the upper bounds in the other two theorems, Section \ref{sec:lower} the lower bound for two projections of large rank, and Section \ref{sec:mean} the lower bound for outputs commuting with the mean.

\section{Two atoms with arbitrary weights}\label{sec:weights}

Let $(X,d)$ be a metric space and write $\sigma_{xy}=\frac12(\delta_x+\delta_y)$, where $x=y$ is allowed.
Every probability measure supported on at most two points has the form
$$
    \mu=\alpha\delta_x+(1-\alpha)\sigma_{xy},\qquad 0\le\alpha\le1,
$$
where $x$ is an atom of largest mass and $\alpha$ is the difference of the masses, with $\alpha=1$ and $x=y$ for a point mass.
Put $B_\mu(u)=\delta_x$ for $0<u<\alpha$ and $B_\mu(u)=\sigma_{xy}$ for $\alpha\le u<1$.
If $\alpha=0$ this does not depend on the order of $x$ and $y$.

\begin{proposition}\label{pr:weights}
    Let $1\le p<\infty$.
    If each of $\mu$ and $\nu$ is supported on at most two points, then
    \begin{equation}\label{eq:decomp}
        W_p(\mu,\nu)^p=\int_0^1W_p(B_\mu(u),B_\nu(u))^p\,du .
    \end{equation}
\end{proposition}

\begin{proof}
    Let $\nu=\beta\delta_z+(1-\beta)\sigma_{zw}$, and assume $\alpha\ge\beta$ by symmetry.
    The right side of \eqref{eq:decomp} is
    \begin{equation}\label{eq:three}
        \beta d(x,z)^p+(\alpha-\beta)W_p(\delta_x,\sigma_{zw})^p+(1-\alpha)W_p(\sigma_{xy},\sigma_{zw})^p .
    \end{equation}
    We may treat the atoms $x,y$ and $z,w$ as labelled, since a coupling can be split proportionally between labels of equal points.
    A coupling is then determined by the mass $h$ sent from $x$ to $z$, and
    $$
        \frac{\alpha+\beta}2\le h\le\frac{1+\beta}2 .
    $$
    The cost is affine in $h$, so its minimum is attained at an endpoint.
    Couple the three parts in \eqref{eq:three} separately.
    In the first part the mass $\beta$ goes from $x$ to $z$.
    In the second part $x$ sends the mass $(\alpha-\beta)/2$ to each of $z,w$.
    In the third part an optimal coupling is one of the two matchings.
    The matching of $x$ with $w$ gives $h=(\alpha+\beta)/2$.
    The other one adds $(1-\alpha)/2$.
    These are exactly the two endpoints, so the better of the two choices gives both sides of \eqref{eq:decomp}.
\end{proof}

\begin{corollary}\label{co:weights}
    Let $\mathcal D_0$ be the set of all $\frac12(\delta_P+\delta_R)$ with $P,R$ projections of rank $r$ on $\HH$, including $P=R$.
    A rule on $\mathcal D_0$ with constant $L$ yields a rule with constant $L$ on all measures supported on at most two projections of rank $r$.
    Consequently $\Lambda_r(\HH)$ is the infimum of the constants of rules on $\mathcal D_0$.
\end{corollary}

\begin{proof}
    Given $Q$ on $\mathcal D_0$ with parameter $v$, let $u$ be uniform on $(0,1)$ and independent of $v$, and put $\widetilde Q(\mu)(u,v)=Q(B_\mu(u))(v)$.
    For each $\mu$ only two members of $\mathcal D_0$ occur, so this is a well defined profile.
    Since $B$ commutes with isometries and is constant on point masses, \eqref{eq:rules} is inherited.
    Integration over $u$ and \eqref{eq:decomp} with $p=1$ give the constant $L$.
\end{proof}

\section{Two lines}\label{sec:lines}

By Corollary \ref{co:weights} we only consider measures $\frac12(\delta_P+\delta_R)$ with $P,R$ of rank one.

\subsection{The lower bound}
Let $K\subset\HH$ be a subspace of dimension two and let $P_K$ be the projection onto it.
For a measure supported on lines of $K$ the unitary $2P_K-1$ fixes the input, so the output of any rule commutes with $P_K$.
Its compression to $K$ is a projection.
Compression does not increase the trace norm, respects unitaries of $K$, extended by the identity, and preserves point masses.
It is therefore enough to work in $\C^2$ and to allow all projections of $\C^2$ as values.

For $p\in\R^3$ let
$$
    S(p)=\begin{pmatrix}p_3&p_1-ip_2\\p_1+ip_2&-p_3\end{pmatrix}.
$$
The projections of rank one are $P_p=(1+S(p))/2$ with $|p|=1$, and $S(v)$ has eigenvalues $\pm|v|$.
Hence
\begin{equation}\label{eq:bloch}
    \|P_p-P_q\|_1=|p-q|,\qquad \|P_p\|_1=\|1-P_p\|_1=1 .
\end{equation}
Unitary conjugation acts on the unit sphere $S^2$ through all rotations.

Let $2t\in[0,\pi]$ be the angle between $p,q\in S^2$.
If $t<\pi/2$, let $a$ be the unit vector in the direction of $p+q$.
The rotation by $\pi$ about $a$ exchanges $p$ and $q$.
Hence the output for $\frac12(\delta_{P_p}+\delta_{P_q})$ takes almost surely one of the values $0,1,P_a,P_{-a}$.
If $t=\pi/2$, take half turns about two perpendicular axes orthogonal to $p$.
Both exchange $p$ and $q$ and no point of the sphere is fixed by both, so only the values $0$ and $1$ remain almost surely.

Let $Q$ be a rule with constant $L$, and let $f(t)$ be the probability that its value has rank one.
All pairs with the same $t$ are conjugate, so $f$ is well defined.
We have $f(0)=1$ and $f(\pi/2)=0$.
Consider two inputs with half-angles $s,t<\pi/2$ and axes $a,b$, and let $h$ be the probability that both outputs have rank one.
By \eqref{eq:bloch} the expected distance of the outputs is at least
$$
    f(s)+f(t)-2h+h\min(|a-b|,|a+b|).
$$
The coefficient of $h$ is negative, and $h\le\min(f(s),f(t))$, so this is at least
\begin{equation}\label{eq:out}
    |f(s)-f(t)|+\min(f(s),f(t))\min(|a-b|,|a+b|).
\end{equation}
If $t=\pi/2$, the same bound holds without the second term.

Let $e_1,e_2,e_3$ be the standard basis of $\R^3$ and put $b_\psi=\cos\psi\,e_2+\sin\psi\,e_3$.
We keep $p=e_1$ fixed and let
$$
    q(t,\psi)=\cos 2t\,e_1+\sin 2t\,b_\psi,\qquad a(t,\psi)=\cos t\,e_1+\sin t\,b_\psi .
$$
Two such inputs have Wasserstein distance at most $\frac12|q(t,\psi)-q(s,\phi)|$.
For $\psi=\phi$ this and \eqref{eq:out} give $|f(s)-f(t)|\le L|\sin(s-t)|$, so $f$ is Lipschitz.
Let $0<t<\pi/2$ be a point of differentiability of $f$ and let $w\in\R$.
We compare the parameters $(t,0)$ and $(t+h,wh)$ and let $h\to0$.
For small $h$ the minimum in \eqref{eq:out} is the distance between the two axes with their chosen orientations.
The speeds of $q$ and $a$ along this line are
$$
    2\sqrt{1+w^2\sin^2t\cos^2t}\quad\text{and}\quad\sqrt{1+w^2\sin^2t}.
$$
With $\varrho=\sqrt{1+w^2\sin^2t}$, which may be any number in $[1,\infty)$, we obtain
\begin{equation}\label{eq:ode}
    |f'(t)|+\varrho f(t)\le L\sqrt{\sin^2t+\varrho^2\cos^2t}\qquad(\varrho\ge1).
\end{equation}
For $t\ge\pi/4$ choose $\varrho=\tan t$.
Then $f'(t)-f(t)\tan t\ge-\sqrt2L\sin t$, that is
$$
    (f(t)\cos t)'\ge-\sqrt2L\sin t\cos t .
$$
Integration from $\pi/4$ to $\pi/2$ gives $f(\pi/4)\le L/2$.
For $t\le\pi/4$ choose $\varrho=1$.
Then $(e^{-t}f(t))'\ge-Le^{-t}$, and integration from $0$ to $\pi/4$ gives
$$
    1\le L(1-e^{-\pi/4})+e^{-\pi/4}f(\pi/4)\le L\left(1-\tfrac12e^{-\pi/4}\right).
$$
This proves $\Lambda_1(\HH)\ge\Ls$.

\subsection{The rule}
Equality in \eqref{eq:ode} suggests the function
\begin{equation}\label{eq:x}
    x(t)=\begin{cases}
        1-\frac12e^{t-\pi/4},&0\le t\le\pi/4,\\
        \frac1{\sqrt2}\cos t,&\pi/4\le t\le\pi/2 .
    \end{cases}
\end{equation}
It is decreasing and continuously differentiable.
Moreover, $\Ls x(0)=1$ and $x(\pi/2)=0$.

Let $\HH$ be an arbitrary Hilbert space, and let $P,R$ be the projections onto the lines spanned by unit vectors $\xi,\eta\in\HH$.
Write $\cos t=|\langle\xi,\eta\rangle|$ for the angle $t\in[0,\pi/2]$ between the lines.
On a plane containing the two lines the eigenvalues of $P+R$ are $1+\cos t$ and $1-\cos t$, including the zero eigenvalue when $P=R$.
In dimension two this $t$ agrees with the half-angle in \eqref{eq:bloch}, since $\Tr(P_pP_q)=(1+p\cdot q)/2$.
For $t<\pi/2$ let $A$ be the projection onto the line of eigenvectors with eigenvalue $1+\cos t$.
Let $u$ be uniform on $(0,1)$ and define
\begin{equation}\label{eq:ruleline}
    Q\big(\tfrac12(\delta_P+\delta_R)\big)(u)=
    \begin{cases}A,&u<\Ls x(t),\\0,&\text{otherwise}.\end{cases}
\end{equation}
For $t=\pi/2$ the value is $0$ and no choice of $A$ is needed.
For $P=R$ we get the constant $P$.
Clearly \eqref{eq:rules} holds.

Take a second pair $P',R'$ with angle $t'$ and bisecting line $A'$.
By symmetry we may assume $t\le t'$.
Write $c=\cos t$, $c'=\cos t'$, $\delta=t'-t$ and $z=\|A-A'\|_1$.
If $t'=\pi/2$ we choose $A'$ as the projection on any line in the range of $P'+R'$, and if $t=\pi/2$ then both outputs vanish and there is nothing to prove.
The expected distance of the two outputs equals $\Ls(x(t)-x(t')+z\,x(t'))$.
The theorem follows once we show
\begin{equation}\label{eq:goal}
    x(t)-x(t')+z\,x(t')\le W,\qquad W=W_1\big(\tfrac12(\delta_P+\delta_R),\tfrac12(\delta_{P'}+\delta_{R'})\big).
\end{equation}

\begin{lemma}\label{lem:two}
    We have $W\ge\sin\delta$ and
    \begin{equation}\label{eq:root}
        W\ge\varrho(z):=\sqrt{(c-c')^2+cc'z^2}.
    \end{equation}
\end{lemma}

\begin{proof}
    The optimal coupling is a matching, and after renaming we may assume that it is $P\mapsto P'$, $R\mapsto R'$.
    If $\theta_1,\theta_2\in[0,\pi/2]$ are the angles between the matched lines, then $W=\sin\theta_1+\sin\theta_2$.
    The angle is the quotient of the spherical distance on the unit sphere by multiplication by scalars of modulus one.
    Its triangle inequality gives $\theta_1+\theta_2\ge\delta$.
    If one of the angles is at least $\delta$ the first claim is clear.
    Otherwise we decrease $\theta_2$ to $\delta-\theta_1$ and use $\sin\theta_1+\sin(\delta-\theta_1)\ge\sin\delta$.

    For the second claim let $M=P+R-P'-R'$.
    It has trace zero, hence
    $$
        W\ge\tfrac12\|M\|_1=\max_{0\le E\le1}\Tr(ME).
    $$
    If $\varrho(z)=0$ there is nothing to prove.
    Otherwise write
    $$
        P+R=(1+c)A+(1-c)B,\qquad P'+R'=(1+c')A'+(1-c')B'
    $$
    with projections $B\perp A$ and $B'\perp A'$ of rank one, chosen arbitrarily if $c=1$ or $c'=1$.
    Let $G$ be a subspace of dimension two containing the ranges of $A$ and $A'$, and let $P_G$ be the projection onto $G$.
    For a unit vector $e\in G$ and $\lambda\in[0,1]$ let $E=ee^*+\lambda(1-P_G)$, where $ee^*$ denotes the projection onto $\C e$.
    Put $\alpha=\langle Ae,e\rangle$, $\alpha'=\langle A'e,e\rangle$.
    If $\eta$ is a unit vector in the range of $B$, then $P_G\eta$ is orthogonal to the range of $A$.
    With $\beta=\|P_G\eta\|^2$ this gives $\Tr(BE)=\beta(1-\alpha)+\lambda(1-\beta)$, and
    $$
        \Tr((P+R)E)=(1+c)\alpha+(1-c)(1-\alpha)+(1-c)(1-\beta)(\lambda+\alpha-1).
    $$
    The same formula holds for the second pair with a number $\beta'\in[0,1]$.
    We take $\lambda=1-\alpha'$.
    Then
    \begin{equation}\label{eq:ME}
        \Tr(ME)=2c\alpha-2c'\alpha'-c+c'+(1-c)(1-\beta)(\alpha-\alpha').
    \end{equation}
    Identify $G$ with $\C^2$ and let $a,a',v\in S^2$ correspond to $A,A',ee^*$.
    Then $\alpha=(1+a\cdot v)/2$ and $\alpha'=(1+a'\cdot v)/2$, so the first four terms in \eqref{eq:ME} sum to $(ca-c'a')\cdot v$.
    We choose $v=(ca-c'a')/|ca-c'a'|$.
    Since $|a-a'|=z$, this sum equals
    $$
        |ca-c'a'|=\sqrt{(c-c')^2+cc'|a-a'|^2}=\varrho(z).
    $$
    Moreover
    $$
        \alpha-\alpha'=\frac{(ca-c'a')\cdot(a-a')}{2\varrho(z)}=\frac{(c+c')(1-a\cdot a')}{2\varrho(z)}\ge0 ,
    $$
    so the last term in \eqref{eq:ME} is nonnegative.
\end{proof}

\begin{proof}[Proof of \eqref{eq:goal}]
    We show that the left side is at most $\max(\sin\delta,\varrho(z))$.
    First note that
    \begin{equation}\label{eq:xcos}
        x(t)\le\cos^2t\quad(0\le t\le\pi/4),\qquad x(t)\le\cos t\quad(0\le t\le\pi/2).
    \end{equation}
    Indeed the first inequality means $e^{-t}\sin^2t\le\frac12e^{-\pi/4}$, and the left side increases while $\tan t\le2$.
    The case $\delta=0$ follows from $zx(t)\le zc=\varrho(z)$.
    If $t\ge\pi/4$, the left side of \eqref{eq:goal} is
    $$
        \frac{(c-c')+c'z}{\sqrt2}\le\sqrt{(c-c')^2+c'^2z^2}\le\varrho(z).
    $$
    Let $t<\pi/4$ and $\delta>0$.
    For $z_0=2\sin(\delta/2)$ we have
    $$
        \varrho(z_0)^2=c^2+c'^2-2cc'\cos\delta=\sin^2\delta .
    $$
    The left side of \eqref{eq:goal} is affine and nondecreasing in $z$ with slope $x(t')$.
    The function $\varrho$ is convex, and
    $$
        \varrho'(z_0)=\frac{cc'z_0}{\sin\delta}=\frac{cc'}{\cos(\delta/2)}\ge cc'\ge x(t').
    $$
    For $t'\le\pi/4$ the last step uses $cc'\ge c'^2$ and \eqref{eq:xcos}, and for $t'\ge\pi/4$ it uses $c\ge1/\sqrt2$.
    So for $z\ge z_0$ we compare with $\varrho(z)$ and for $z\le z_0$ with $\sin\delta$, and in both cases it suffices to treat $z=z_0$.
    We have to show $x(t)\le H(t')$, where
    $$
        H(t')=\sin(t'-t)+\big(1-2\sin\tfrac{t'-t}2\big)x(t').
    $$
    Here $H(t)=x(t)$.
    With $y=\sin(\delta/2)$,
    $$
        H'(t')=\cos\delta-\cos(\delta/2)x(t')+(1-2y)x'(t').
    $$
    If $t'\le\pi/4$, then $x'=-(1-x)$ and
    $$
        H'(t')\ge1-2y^2-x(t')-(1-2y)(1-x(t'))=2y\big(1-x(t')-y\big)\ge0,
    $$
    because $2(1-x(t'))=e^{t'-\pi/4}\ge1+t'-\pi/4\ge t'\ge2y$.
    If $t'\ge\pi/4$ and $y\le1/2$, then
    $$
        H'(t')\ge1-2y^2-\frac{\cos t'+\sin t'}{\sqrt2}+\frac{2y\sin t'}{\sqrt2}\ge y-2y^2\ge0 .
    $$
    If $t'\ge\pi/4$ and $y\ge1/2$, then $(1-2y)x'(t')\ge0$ and $\cos\delta\ge\cos t'\ge x(t')$, so again $H'(t')\ge0$.
    Hence $H(t')\ge x(t)$, which completes the proof of \eqref{eq:goal} and of Theorem \ref{th:lines}.
\end{proof}

\begin{remark}
    The lower bound uses only measures on lines in a fixed plane.
    Hence $\Ls$ is also a lower bound for the constant of any rule on all measures on the projections of $\C^n$, $n\ge2$.
    We do not know whether $\Ls$ is attained for all measures on the projections of $\C^2$.
\end{remark}

\section{Upper bounds from weighted thresholds}\label{sec:upper}

For a selfadjoint operator $A$ let $E_A(s)=\ind_{[s,\infty)}(A)$.
In this section $X$ and $Y$ are selfadjoint contractions, and
$$
    J=\{s\in[-1,1]:\dist(s,\spec X)\ge b\},\qquad 0<b<1 .
$$
Only the distance to the spectrum of the first operator is controlled.
For $0<\eta<1$ let
\begin{equation}\label{eq:weights}
    w_\pm(s)=1+\eta\pm s,\quad
    c_\eta=\frac1{2\arcsin(1/(1+\eta))},\quad
    g_\eta(s)=\frac12+c_\eta\arcsin\frac s{1+\eta}.
\end{equation}
Then $g_\eta$ increases from $0$ to $1$ on $[-1,1]$, $g_\eta'=c_\eta(w_+w_-)^{-1/2}$, and $c_\eta\to1/\pi$ as $\eta\to0$.

For later use put
$$
    H_\eta(b)=\frac12\log\frac{2+\eta}{\eta}+\frac b{8\eta}\log\frac4b .
$$
We keep the dependence on $\eta$ explicit because we shall let it decrease with the rank.

\begin{lemma}\label{lem:threshold}
    \begin{enumerate}
        \item If $X-Y$ is of trace class, then
        $$
            \int_J\tfrac12\|E_X(s)-E_Y(s)\|_1\,ds\le\tfrac12\log(4/b)\,\|X-Y\|_1 .
        $$
        \item If $X=P+R-1$ and $Y=P+S-1$ with finite rank projections $P,R,S$, then
        $$
            \int_Jg_\eta'(s)\|E_X(s)-E_Y(s)\|_1\,ds\le c_\eta\big(\log(4/b)+H_\eta(b)\big)\|X-Y\|_1 .
        $$
    \end{enumerate}
\end{lemma}

\begin{proof}
    Put $D=X-Y$.
    For (1) we may restrict to the closed span of all words in $X,Y$ applied to the range of $D$.
    This is a separable reducing subspace, and $X=Y$ on its orthogonal complement.
    For each vector in this subspace the spectral projections applied to it are measurable in $s$, and the trace norms below are measurable by finite-dimensional compression.
    Write $D=\sum_\ell a_\ell u_\ell v_\ell^*$ with $a_\ell>0$, unit vectors $u_\ell,v_\ell$, and $\sum_\ell a_\ell=\|D\|_1$.
    In (1) this is a singular value decomposition, and we put $w_\pm=1$, $c=1/2$ and take either sign $\sigma$ below.
    In (2) we use
    $$
        D=R-S=R(1-S)-(1-R)S .
    $$
    The two terms have orthogonal ranges and orthogonal initial spaces, so we may take singular value decompositions of each of them separately.
    We claim that in (2) for each $\ell$ there is a sign $\sigma$ with
    \begin{equation}\label{eq:sign}
        \langle w_\sigma(X)^{-1}u_\ell,u_\ell\rangle\le1,\qquad
        \langle w_{-\sigma}(Y)^{-1}v_\ell,v_\ell\rangle\le1 .
    \end{equation}
    For the terms from $R(1-S)$ take $\sigma=+$.
    Then $u_\ell\in\ran R$, $v_\ell\in\ran(1-S)$ and
    $$
        w_+(X)=\eta+P+R\ge u_\ell u_\ell^*,\qquad w_-(Y)=\eta+(1-P)+(1-S)\ge v_\ell v_\ell^* .
    $$
    If $w\ge uu^*$ and $w$ is invertible, then $w^{-1/2}uu^*w^{-1/2}\le1$, which means $\langle w^{-1}u,u\rangle\le1$.
    For the terms from $(1-R)S$ take $\sigma=-$ and use $w_-(X)\ge1-R$ and $w_+(Y)\ge S$ in the same way.

    Fix $s\in J$ and abbreviate $E_X=E_X(s)$, $E'_X=1-E_X$, and similarly for $Y$.
    Since $E_X-E_Y=E_XE'_Y-E'_XE_Y$, we estimate the two products.
    Differentiating $e^{-\tau(X-s)}E_X E'_Y e^{\tau(Y-s)}$ in $\tau$ and integrating gives
    $$
        E_XE'_Y=\int_0^\infty e^{-\tau(X-s)}E_X\,D\,E'_Y e^{\tau(Y-s)}\,d\tau .
    $$
    Indeed, the product being differentiated tends to zero in operator norm, and its derivative is bounded in trace norm by $e^{-b\tau}\|D\|_1$.
    For $E'_XE_Y$ one reverses both exponents and replaces $D$ by $-D$.

    For one term $uv^*$ of the decomposition, omit its coefficient and consider the first product.
    The trace norm of the resulting integrand, multiplied by the threshold density, is $c AB$, where
    $$
        A=\frac{\|e^{-\tau(X-s)}E_X u\|}{\sqrt{w_\sigma(s)}},\qquad
        B=\frac{\|e^{\tau(Y-s)}E'_Y v\|}{\sqrt{w_{-\sigma}(s)}} .
    $$
    Here $c=c_\eta$ in (2), and we use the constant weights specified above in (1).
    Apply $2AB\le e^{b\tau}A^2+e^{-b\tau}B^2$ before integrating.
    By the spectral theorem and Tonelli's theorem the integral of the first square with its exponential factor is the average, in the spectral measure of $X$ at $u$, of
    $$
        \int_{J\cap\{s\le\lambda\}}
        \frac{ds}{(2|\lambda-s|-b)w_\sigma(s)} .
    $$
    For the second square use the spectral measure of $Y$ at $v$, the side $s>\lambda$, the denominator $2|\lambda-s|+b$ and the weight $w_{-\sigma}$.
    For the product $E'_XE_Y$ the two sides of the thresholds are reversed.

    Write $x=|\lambda-s|$.
    In (2), fixing $\sigma$, exactly one of the two products has $w(\lambda)=w(s)+x$ on both its spectral sides, with the respective weights $w$.
    This is $E_XE'_Y$ for $\sigma=+$ and $E'_XE_Y$ for $\sigma=-$.
    For the other product $w(\lambda)\le w(s)$ on both sides.
    Factor out $1/w(\lambda)$ in each integral.
    The contribution of $1$ in the ratio $w(\lambda)/w(s)$ is bounded on the $X$ and $Y$ sides respectively by
    $$
        \int_b^2\frac{dx}{2x-b}=\frac12\log\frac{4-b}{b},
        \qquad
        \int_0^2\frac{dx}{2x+b}=\frac12\log\frac{4+b}{b}.
    $$
    Their sum is at most $\log(4/b)$.

    Only one product needs the extra term $x/w(s)$ in this ratio.
    Use
    $$
        \frac{x}{2x-b}=\frac12+\frac b{2(2x-b)}\quad(x\ge b),
        \qquad
        \frac{x}{2x+b}\le\frac12 .
    $$
    Since $w\ge\eta$ and $\int_{-1}^1 ds/w(s)=\log((2+\eta)/\eta)$, the sum of the two extra contributions is at most
    $$
        \log\frac{2+\eta}{\eta}+\frac b{4\eta}\log\frac4b=2H_\eta(b).
    $$
    The spectral averages of the factors $1/w(\lambda)$ are at most one by \eqref{eq:sign}.
    Including the factor $c/2$ and both products gives $c(\log(4/b)+H_\eta(b))$.
    In (1) the weights are constant and there are no extra terms.
    Summing with coefficients $a_\ell$ proves the lemma.
\end{proof}

To use this lemma we have to remove small spectral gaps.
As in \cite[Section 3]{Bo2026} we do this by isotonic regression.
Let $M\ge1$ and $0<\alpha<1/2$.
Let $T$ be the Euclidean nearest point projection of $\R^M$ onto the cone of nonincreasing sequences.
For $1\ge x_1\ge\dots\ge x_M\ge0$ put
\begin{equation}\label{eq:reg}
    z=T\Big(\big(x_i-\alpha\tfrac{M+1-i}{M+1}\big)_{i=1}^M\Big),\qquad
    u_i=\min\Big\{1,\max\Big\{0,\frac{z_i}{1-\alpha}\Big\}\Big\}.
\end{equation}

\begin{lemma}\label{lem:reg}
    Let $u,\tilde u$ correspond to $x,\tilde x$, and put $x_{M+1}=u_{M+1}=0$.
    Then for $1\le i\le M$
    $$
        0\le u_i-u_{i+1}\le\frac{(x_i-x_{i+1}-\alpha/(M+1))_+}{1-\alpha},
    $$
    and
    $$
        \sum_{i=1}^M|u_i-\tilde u_i|\le\frac1{1-\alpha}\sum_{i=1}^M|x_i-\tilde x_i| .
    $$
    If all $x_i\in\{0,1\}$, then $u=x$.
\end{lemma}

\begin{proof}
    Let $y_i=x_i-\alpha(M+1-i)/(M+1)$.
    If $i<M$ and $z_i>z_{i+1}$, then $z_i$ can be slightly decreased and $z_{i+1}$ slightly increased within the cone.
    Optimality gives $z_i\le y_i$ and $z_{i+1}\ge y_{i+1}$, so $z_i-z_{i+1}\le y_i-y_{i+1}=x_i-x_{i+1}-\alpha/(M+1)$.
    The last entry can always be decreased, hence $z_M\le y_M=x_M-\alpha/(M+1)$.
    This gives the first estimate.
    For the second one it is enough that $T$ is a contraction in the $\ell^1$ norm.
    This is contained in \cite[Theorem~1 and Lemma~1]{YaBa2018}.
    A direct argument is as follows.
    For $y\le y'$ replacing $T(y),T(y')$ by their coordinatewise minimum and maximum does not increase the sum of the squared errors, so $T$ preserves the order by uniqueness.
    Adding constants to the fit shows that $T$ preserves the sum of the coordinates.
    Therefore $\sum_i|T(y)_i-T(y')_i|\le\sum_i(T(y\vee y')_i-T(y\wedge y')_i)=\sum_i|y_i-y'_i|$.
    Finally, let $x$ consist of ones followed by zeros.
    Then $y_i\ge1-\alpha$ at the ones and $y_i\le0$ at the zeros.
    Replacing $z_i$ by $\max(z_i,1-\alpha)$ at the ones and by $\min(z_i,0)$ at the zeros keeps the order and does not increase the error.
    By uniqueness nothing changes, and $u=x$.
\end{proof}

Let $g:[-1,1]\to[0,1]$ be an increasing $C^1$ bijection and $G=\max g'$.
For a selfadjoint contraction $X$ with $\rank(X+1)\le M$ list its eigenvalues greater than $-1$ with multiplicities in decreasing order, padding with $-1$ to length $M$.
Denote the resulting list by $\lambda_1\ge\dots\ge\lambda_M$.
Padding is formal if $M>\dim\HH$.
Apply \eqref{eq:reg} to $x_i=g(\lambda_i)$, and let $F(X)$ be the operator with the eigenvectors of $X$, where $\lambda_i$ is replaced by $u_i$ and all remaining eigenvalues, which are equal to $-1$, are replaced by $0$.
By Lemma \ref{lem:reg} equal eigenvalues are replaced by equal ones and the padded entries give zero.
Thus $F(X)$ is well defined and $F(UXU^*)=UF(X)U^*$.
We also have $F(2P-1)=P$ for a projection $P$ of rank at most $M$.

\begin{lemma}\label{lem:transfer}
    Let $X,Y$ be selfadjoint contractions with $X+1$ and $Y+1$ of rank at most $M$.
    Write $\lambda_i,\beta_i$ for their respective lists.
    With $b=\alpha/(2(M+1)G)$ in the definition of $J$, we have
    $$
        \begin{aligned}
            &\int_0^1\|E_{F(X)}(\tau)-E_{F(Y)}(\tau)\|_1\,d\tau\\
            &\qquad\le\frac1{1-\alpha}\Big(\int_Jg'(s)\|E_X(s)-E_Y(s)\|_1\,ds+2\sum_{i=1}^M|g(\lambda_i)-g(\beta_i)|\Big).
        \end{aligned}
    $$
\end{lemma}

\begin{proof}
    Let $x_i=g(\lambda_i)$ and $u_i$ be as above for $X$, and let $\beta_i,\tilde u_i$ be the eigenvalues of $Y$ and the corresponding values.
    We define a nondecreasing function $\psi:[0,1]\to[0,1]$ with $\psi(0)=0$ and $\psi(x_i)=u_i$.
    If $u_i>u_{i+1}$, where $x_{M+1}=u_{M+1}=0$, then $x_i-x_{i+1}>\alpha/(M+1)$.
    We let $\psi$ be constant on the two end pieces of $[x_{i+1},x_i]$ of length $\alpha/(2(M+1))$ and linear between them.
    On the other intervals between consecutive points, and on $[x_1,1]$, we let $\psi$ be constant.
    By Lemma \ref{lem:reg} the slope is at most $1/(1-\alpha)$.
    For $\varphi=\psi\circ g$ we get $F(X)=\varphi(X)$ and
    $$
        0\le\varphi'\le\frac{g'\ind_J}{1-\alpha}\quad\text{almost everywhere},
    $$
    since a point $s$ with $|g(s)-g(\lambda)|\ge\alpha/(2(M+1))$ satisfies $|s-\lambda|\ge b$.
    Changing variables on the intervals where $\varphi$ increases gives
    $$
        \int_0^1\|E_{\varphi(X)}(\tau)-E_{\varphi(Y)}(\tau)\|_1\,d\tau=\int_{-1}^1\varphi'(s)\|E_X(s)-E_Y(s)\|_1\,ds .
    $$
    The operators $\varphi(Y)$ and $F(Y)$ are diagonal in one basis, and $\varphi(\lambda_i)=u_i$.
    Hence
    $$
        \begin{aligned}
            \int_0^1\|E_{\varphi(Y)}(\tau)-E_{F(Y)}(\tau)\|_1\,d\tau
            &=\sum_i|\varphi(\beta_i)-\tilde u_i|\\
            &\le\sum_i|\varphi(\beta_i)-\varphi(\lambda_i)|+\sum_i|u_i-\tilde u_i| .
        \end{aligned}
    $$
    Each sum is at most $(1-\alpha)^{-1}\sum_i|g(\lambda_i)-g(\beta_i)|$, by the Lipschitz bound on $\psi$ and by Lemma \ref{lem:reg}, respectively.
    The triangle inequality proves the claim.
\end{proof}

A bound by $G\|X-Y\|_1$ for the sum in Lemma \ref{lem:transfer} loses precision as $\eta$ tends to zero.
For pairs of projections we can instead use the square roots of $1+X$ and $1-X$.

\begin{lemma}\label{lem:angle}
    For the lists in Lemma \ref{lem:transfer} we have
    $$
        \sum_{i=1}^M|\lambda_i-\beta_i|\le\|X-Y\|_1 .
    $$
    If $X=P+R-1$ and $Y=P+S-1$ as in Lemma \ref{lem:threshold}(2), then
    $$
        \sum_{i=1}^M|g_\eta(\lambda_i)-g_\eta(\beta_i)|
        \le2\sqrt2\,c_\eta\|R-S\|_1 .
    $$
\end{lemma}

\begin{proof}
    It suffices to work on a finite-dimensional space containing the ranges of $X+1$ and $Y+1$.
    We can add copies of $-1$ to both operators as needed and include all common trailing eigenvalues in the sums.
    By the minimax principle the eigenvalues of $Y+(X-Y)_+$ dominate both ordered lists.
    Comparing with this common upper bound and taking traces gives the first estimate, since $2\Tr((X-Y)_+)-\Tr(X-Y)=\|X-Y\|_1$.

    For rectangular matrices $B,C$ of the same size the sum of the absolute differences of their ordered singular values is at most $\|B-C\|_1$.
    Indeed, apply the first estimate, after scaling, to the selfadjoint matrices with off-diagonal blocks $B,B^*$ and $C,C^*$ and zero diagonal blocks.
    Each singular value occurs with both signs.
    The row operators $[P\ R]$ and $[P\ S]$ have squares of singular values given by the eigenvalues of $1+X$ and $1+Y$, respectively.
    Using also $[1-P\ \ 1-R]$ and $[1-P\ \ 1-S]$ gives
    $$
        \sum_i|\sqrt{1\pm\lambda_i}-\sqrt{1\pm\beta_i}|\le\|R-S\|_1
    $$
    for each sign, reversing both lists for the minus sign.
    Finally, on $(-1,1)$ we have
    $$
        g_\eta'(s)\le\frac{c_\eta}{\sqrt{1-s^2}}
        \le\sqrt2\,c_\eta\frac{d}{ds}\big(\sqrt{1+s}-\sqrt{1-s}\big).
    $$
    Integrating between corresponding eigenvalues and summing proves the second estimate.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem \ref{th:rank}]
    Let $M=2r$ and $g=g_\eta$, and let $\tau$ be uniform on $(0,1)$.
    For projections $P,R$ of rank $r$ put
    $$
        Q\big(\tfrac12(\delta_P+\delta_R)\big)(\tau)=E_{F(P+R-1)}(\tau).
    $$
    The operator $P+R-1$ is a contraction and $P+R$ has rank at most $2r$, so $F$ is defined.
    The rule is symmetric in $P,R$ and satisfies \eqref{eq:rules}.
    When only one projection changes, from $R$ to $S$, Lemmas \ref{lem:threshold}(2), \ref{lem:transfer} and \ref{lem:angle} bound the expected distance by $\kappa\|R-S\|_1$, where
    $$
        \kappa=\frac{c_\eta}{1-\alpha}
        \left(\log\frac4b+H_\eta(b)+4\sqrt2\right),
        \quad b=\frac{\alpha}{2(2r+1)G},
        \quad G=\frac{c_\eta}{\sqrt{\eta(2+\eta)}} .
    $$
    For two pairs choose the better matching and change one projection at a time.
    The total cost of the changes is $2W_1$, so Corollary \ref{co:weights} gives $\Lambda_r(\HH)\le2\kappa$.
    For large $r$ put $l=\log r$, $\eta=l^{-2}$ and $\alpha=l^{-1}$.
    Then $c_\eta=1/\pi+O(1/l)$, $G$ is of order $l$ and $b$ is of order $1/(rl^2)$.
    Consequently
    $$
        \log(4/b)=l+2\log l+O(1),\qquad H_\eta(b)=\log l+O(1).
    $$
    This gives the uniform bound
    \begin{equation}\label{eq:rankupper}
        \Lambda_r(\HH)\le\frac2\pi(\log r+3\log\log r)+O(1).
    \end{equation}
\end{proof}

The same upper bound holds when both ranks are at most $r$ and may differ.
Indeed, none of the estimates uses equality of the ranks, and the proof of Corollary \ref{co:weights} applies to this domain as well.

\begin{proof}[Proof of the upper bounds in Theorem \ref{th:mean}]
    Let $A_\mu=\int P\,d\mu$, $M=n$ and $g(s)=(1+s)/2$.
    We define $Q(\mu)(\tau)=E_{F(2A_\mu-1)}(\tau)$.
    This rule satisfies \eqref{eq:rules} and depends only on the mean.
    Here $G=1/2$ and $b=\alpha/(n+1)$.
    Integrating over a coupling gives $\|A_\mu-A_\nu\|_1\le W_1(\mu,\nu)$.
    By Lemmas \ref{lem:threshold}(1), \ref{lem:transfer} and \ref{lem:angle} the rule has constant at most
    $$
        \frac{\log(4(n+1)/\alpha)+2}{1-\alpha} .
    $$
    Taking $\alpha=1/\log n$ for large $n$ gives an upper bound of $\log n+\log\log n+O(1)$.
\end{proof}

\section{The lower bound for two projections}\label{sec:lower}

We start with a statement about diagonal projections and a discrete Hilbert transform.
Let $m$ be even, $\omega=e^{2\pi i/m}$, and index the coordinates of $\C^m$ by $0,\dots,m-1$.
Let $Z=\diag(\omega^j)$, let $\mathcal F=(\omega^{jk}/\sqrt m)_{j,k}$, and
$$
    U=\mathcal F\diag(1_{m/2},-1_{m/2})\mathcal F^* .
$$
Conjugation by $\mathcal F$ transforms $Z$ into a cyclic shift.
Exactly two of its entries connect coordinates with different signs, so for $m\ge4$
\begin{equation}\label{eq:four}
    \|Z-UZU^*\|_1=4 .
\end{equation}
Summing a geometric series we get for odd $i-j$
\begin{equation}\label{eq:entries}
    |U_{ij}|=\frac2{m|\sin(\pi(i-j)/m)|}\ge\frac2{\pi|i-j|} .
\end{equation}

\begin{lemma}\label{lem:match}
    Let $\epsilon_1,\dots,\epsilon_N$ be a sequence of bits with at least $q$ zeros and at least $q$ ones.
    There are disjoint pairs $\{i_\ell,j_\ell\}$, $1\le\ell\le q$, such that $\epsilon_{i_\ell}\ne\epsilon_{j_\ell}$ and $|i_\ell-j_\ell|$ is odd and at most $2\ell-1$.
\end{lemma}

\begin{proof}
    Successively remove two different bits which are adjacent in the remaining sequence.
    Before the step $\ell\le q$ both values are still present, so this is possible.
    Between the two positions chosen in step $\ell$ only complete pairs removed earlier occur, hence there is an even number, at most $2\ell-2$, of positions between them.
\end{proof}

\begin{lemma}\label{lem:comm}
    Let $\Xi$ be a diagonal projection on $\C^m$ of rank $a$ and $q=\lfloor\min(a,m-a)/2\rfloor$.
    Then
    $$
        \|\Xi-U\Xi U^*\|_1\ge\frac8\pi\sum_{\ell=1}^q\frac1{2\ell-1}.
    $$
\end{lemma}

\begin{proof}
    The number of ones in $m/2$ cyclically consecutive positions changes by at most one when the window is shifted by one.
    Shifting it by $m/2$ gives the complementary window.
    Hence the circle can be divided into two windows whose numbers of ones differ by at most one.
    Each of them contains at least $q$ ones and at least $q$ zeros.
    We apply Lemma \ref{lem:match} in both windows.
    Estimate \eqref{eq:entries} remains valid with the distance measured in the window, by periodicity and since $m$ is even.
    For a chosen pair $\{i,j\}$ the entries of $\Xi U-U\Xi$ at $(i,j)$ and $(j,i)$ have modulus $|U_{ij}|=|U_{ji}|$.
    All these positions, for all pairs, lie in different rows and in different columns.
    The sum of the moduli of such entries is at most the trace norm, by duality with a partial permutation matrix with phases.
    Since $\|\Xi-U\Xi U^*\|_1=\|\Xi U-U\Xi\|_1$, the two windows and the two entries for each pair give the inequality.
\end{proof}

In both lower bounds we use the following estimate.
It keeps track of the number of available pairs at each length, so we need no single event on which all the pairs are present.

\begin{lemma}\label{lem:bits}
    Let $l\to\infty$ and let $m$ satisfy $m/l\to\infty$ and $\log m\le l$.
    In a random list of $m$ bits let $b_0,b_1$ count the zeros and ones and put $q=\lfloor\min(b_0,b_1)/2\rfloor$.
    Suppose there are two ordered blocks of distinct positions, each of length $4J$ with $J=\lfloor m/(8l)\rfloor$.
    In one block the prescribed bit is zero and in the other it is one.
    At offset $h=0,\dots,4J-1$ in either block suppose that the probability of a wrong bit is at most $C(1/l+lh/m)$.
    Then
    $$
        \E\left(2\sum_{j=1}^q\frac1{2j-1}\right)\ge\log(m/l)-O(1),
    $$
    where the implicit constant depends only on $C$.
\end{lemma}

\begin{proof}
    For $1\le j\le J$, the event $q<j$ requires more than $2j$ errors in the first $4j$ positions of at least one block.
    Markov's inequality gives $\Pr(q<j)=O(1/l+lj/m)$.
    Summing the probabilities $\Pr(q\ge j)$ with weights $2/(2j-1)$ up to $J$ gives at least
    $$
        \log J-O\left(\frac{\log J}l+\frac{lJ}m\right)=\log(m/l)-O(1).
    $$
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem \ref{th:rank}]
    Let $l=\log r$ and $m=2\lfloor r/(2l^2)\rfloor$, with $r$ large.
    All constants in $O(\cdot)$ below are absolute.
    Let $Q$ be a rule on the measures $\frac12(\delta_P+\delta_R)$ with $\rank P=\rank R=r$, with constant $L$.
    We may assume $L\le l$.
    Since $\dim\HH\ge2r$ we can choose a subspace
    $$
        K=\C^m\oplus\C^m\oplus\C^{r-m}\oplus\C^{r-m}\subset\HH .
    $$
    Let $P_+$ and $P_-$ act on the first two summands by
    \begin{equation}\label{eq:graphs}
        \frac12\begin{pmatrix}1&Z^{\mp1}\\Z^{\pm1}&1\end{pmatrix},
    \end{equation}
    on the third summand as the identity, and as zero on the fourth one and on $K^\perp$.
    These are projections of rank $r$.
    Let $\mu=\frac12(\delta_{P_+}+\delta_{P_-})$.

    \emph{Symmetries.}
    Let $a_j,b_j$ be the standard bases of the first two summands, and
    $$
        e_j=(a_j+b_j)/\sqrt2,\qquad f_j=(a_j-b_j)/\sqrt2 .
    $$
    Changing the sign on $K^\perp$, on a plane spanned by $e_j,f_j$, or on a coordinate vector of the last two summands of $K$ fixes $P_+$ and $P_-$.
    The exchange of the first two summands maps $P_+$ to $P_-$ and acts by $e_j\mapsto e_j$, $f_j\mapsto-f_j$.
    These finitely many symmetries fix $\mu$.
    Therefore $Q(\mu)$ almost surely commutes with $P_K$, and its compression to $K$ is diagonal in the basis consisting of $e_j,f_j$ and the coordinate vectors of the last two summands.
    Let $\xi_j,\zeta_j\in\{0,1\}$ be the diagonal entries at $e_j$ and $f_j$.

    \emph{The values near two points.}
    In the plane of $e_j,f_j$ the projection $P_\pm$ is the line spanned by $(1+\omega^{\pm j})e_j+(1-\omega^{\pm j})f_j$.
    Hence $e_0,f_{m/2}$ are in the range of both $P_\pm$, and $f_0,e_{m/2}$ are in the kernel of both.
    Let $P_0$ be the projection onto the span of all $e_j$ and of the third summand.
    It has rank $r$ and $W_1(\mu,\delta_{P_0})\le2m$.
    So the expected number of diagonal entries of $Q(\mu)$ which differ from those of $P_0$ is at most $2mL$.
    Exchanging either of $e_0,f_{m/2}$ with a basis vector of the third summand fixes $\mu$.
    The same holds for $f_0,e_{m/2}$ and the fourth summand.
    Averaging over the $r-m$ basis vectors of the third or of the fourth summand we get
    $$
        \Pr(\xi_0=0),\ \Pr(\zeta_0=1),\ \Pr(\xi_{m/2}=1),\ \Pr(\zeta_{m/2}=0)\le\frac{2mL}{r-m}=O(1/l).
    $$
    For $j=0,m/2$ and $0<h<4J$, where $J$ is as in Lemma \ref{lem:bits}, exchange the indices $j$ and $j+h$ in both of the first two summands.
    In each of two planes the affected lines make angle $\pi h/m$, so the unitary moves each $P_\pm$ by $4\sin(\pi h/m)$ in trace norm.
    The output moves by $2(|\xi_j-\xi_{j+h}|+|\zeta_j-\zeta_{j+h}|)$.
    Thus
    $$
        \E\big(|\xi_j-\xi_{j+h}|+|\zeta_j-\zeta_{j+h}|\big)\le2\pi Lh/m .
    $$
    For $\xi$ the two blocks beginning at $0$ and $m/2$ therefore satisfy Lemma \ref{lem:bits} with prescribed bits one and zero.
    For $\zeta$ their roles are reversed.

    \emph{Comparison.}
    Let $V=U\oplus U$ on the first two summands and the identity elsewhere, and let $\nu=(\operatorname{Ad}_V)_*\mu$.
    By \eqref{eq:graphs} the difference $P_\pm-VP_\pm V^*$ has two mutually adjoint off-diagonal blocks, equal up to adjoints to $\frac12(Z-UZU^*)$.
    So \eqref{eq:four} gives $W_1(\mu,\nu)\le4$.
    In the coordinates $e_j,f_j$ the operator $V$ again acts as $U\oplus U$.
    Applying Lemmas \ref{lem:comm} and \ref{lem:bits} to each diagonal block gives
    $$
        4L\ge\E\|Q(\mu)-VQ(\mu)V^*\|_1
        \ge\frac8\pi\log(m/l)-O(1).
    $$
    Here the empty sum in Lemma \ref{lem:comm} is zero.
    Since $\log(m/l)=\log r-3\log\log r-O(1)$, we get
    \begin{equation}\label{eq:explicit}
        \Lambda_r(\HH)\ge\frac2\pi(\log r-3\log\log r)-O(1)
        \qquad(\dim\HH\ge2r).
    \end{equation}
    This completes the proof of Theorem \ref{th:rank}.
\end{proof}

Restricting a rule on all measures on the projections of $\C^n$ to two projections of rank $\lfloor n/2\rfloor$ gives the lower bound in Theorem \ref{th:mean}(2).

\begin{remark}
    The weight $(w_+w_-)^{-1/2}$ in Section \ref{sec:upper} and the measure $\mu$ above match.
    The eigenvalues of $P_++P_--1$ on the first two summands are $\pm\cos(2\pi j/m)$.
    Their limiting density is proportional to $(1-s^2)^{-1/2}$, whose distribution function is the limit of $g_\eta$ as $\eta\downarrow0$.
\end{remark}

\section{Outputs commuting with the mean}\label{sec:mean}

We prove the lower bound in Theorem \ref{th:mean}(1) assuming only \eqref{eq:commute}.
The rule may distinguish measures with the same mean.
The main step is to realize a small rotation of a mean by a small change of the input law, with the original input approached on one side of the comparison.
In \cite[Section 6]{Bo2026} a common part of two laws was used to realize a positive rank-one perturbation.
Here the perturbation has both signs and the two laws must also approximate a prescribed law.

Let $Q$ have constant $L$ on all probability measures on projections in $\C^n$.
For $0\le A\le1$ let $\theta_A$ denote the law of $E_A(\tau)$ for $\tau$ uniform on $(0,1)$.
Its mean is $A$.
For diagonal $A,B$ the same parameter gives $W_1(\theta_A,\theta_B)\le\|A-B\|_1$, and hence
\begin{equation}\label{eq:diag}
    \E\|Q(\theta_A)-Q(\theta_B)\|_1\le L\|A-B\|_1 .
\end{equation}
All changes of coordinate signs fix $\theta_A$ when $A$ is diagonal, so $Q(\theta_A)$ is then almost surely diagonal.

\subsection{Small rotations}
Let $\C^n=K\oplus K_1\oplus K_0$ with $K=\C^m$, and let $S$ be the projection onto $K_1$.
Let $A$ be diagonal with distinct entries $a_1,\dots,a_m$ in $(0,1)$ on $K$, equal to $1$ on $K_1$ and to $0$ on $K_0$.
Let $\Xi$ denote the compression of $Q(\theta_A)$ to $K$.

\begin{lemma}\label{lem:rotation}
    If $Q$ satisfies \eqref{eq:commute}, then for every skew-adjoint matrix $\Theta$ on $K$, extended by zero to $\C^n$,
    $$
        \E\|[\Theta,\Xi]\|_1\le L\|[\Theta,A]\|_1 .
    $$
\end{lemma}

\begin{proof}
    For $t>0$ put $V_t=\exp(t\Theta)$, $B_t=V_tAV_t^*$ and $D=A-B_t$.
    We first construct probability measures $\mu_t,\nu_t$ with means $A,B_t$ such that
    \begin{equation}\label{eq:lift}
        W_1(\mu_t,\nu_t)\le\|D\|_1,\qquad
        W_1(\mu_t,\theta_A)\to0\quad(t\downarrow0).
    \end{equation}
    Choose $0<\delta<1/2$ with $\delta\le a_j\le1-\delta$ for all $j$.
    Both $D_+$ and $D_-$ are supported on $K$ and have trace $w=\|D\|_1/2$.
    If $w=0$ take both laws equal to $\theta_A$.
    Otherwise split the spectral weights of the two parts using a common refinement to get
    $$
        D_+=\sum_i w_iR_i,\qquad D_-=\sum_i w_iR'_i,\qquad \sum_i w_i=w ,
    $$
    where $w_i>0$ and $R_i,R'_i$ are rank-one projections on $K$ with $R_iR'_i=0$.
    For small $t$ we have $h=w/\delta<1$.
    The operator
    $$
        C=\frac{hA-D_+-wS}{h-w}
    $$
    is a positive contraction.
    Indeed, on $K$ we have $0\le h\delta-w\le hA-D_+\le h(1-\delta)=h-w$.
    On $K_1$ and $K_0$ the operator $C$ agrees with $S$.
    Define a common measure $\rho$ of mass $1-w$ and two probability measures by
    $$
        \begin{aligned}
            \rho&=(1-h)\theta_A+(h-w)\theta_C,\\
            \mu_t&=\rho+\sum_i w_i\delta_{S+R_i},\qquad
            \nu_t=\rho+\sum_i w_i\delta_{S+R'_i}.
        \end{aligned}
    $$
    Their means are $A$ and $A-D$.
    Coupling the common part identically and matching corresponding atoms costs $2w$.
    The difference of the means gives the reverse inequality, so this coupling is optimal.
    Also $W_1(\mu_t,\theta_A)\le nh\to0$, since the diameter of the set of projections is $n$.
    This proves \eqref{eq:lift}.

    By \eqref{eq:commute} and simplicity of the eigenvalues on $K$, the compressions to $K$ of $Q(\mu_t)$ and $V_t^*Q(\nu_t)V_t$ are diagonal projections, say $\Xi_t$ and $\Xi'_t$.
    In particular
    $$
        \E\|\Xi_t-\Xi\|_1\le L W_1(\mu_t,\theta_A)\to0 .
    $$
    For fixed $m$ there are only finitely many diagonal projections on $K$.
    Distinct ones have distance at least one, whereas $\|X-V_tXV_t^*\|_1$ tends to zero uniformly over this finite set.
    Thus, for all sufficiently small $t$, the nearest rotated diagonal projection to $X$ is $V_tXV_t^*$.
    Compression and \eqref{eq:lift} now give
    $$
        L\|D\|_1\ge\E\|\Xi_t-V_t\Xi'_tV_t^*\|_1
        \ge\E\|\Xi_t-V_t\Xi_tV_t^*\|_1 .
    $$
    Divide by $t$ and let $t\downarrow0$ with $n$ fixed.
    On the finite set of diagonal projections the quotients $\|X-V_tXV_t^*\|_1/t$ converge uniformly to $\|[\Theta,X]\|_1$.
    Since $\Pr(\Xi_t\ne\Xi)\to0$ and $\|D\|_1/t\to\|[\Theta,A]\|_1$, the assertion follows.
\end{proof}

\subsection{Equally spaced eigenvalues}
We now use the same counting argument as for two projections, with the eigenvalues spread uniformly over the unit interval.

\begin{proof}[Proof of the lower bound in Theorem \ref{th:mean}(1)]
    Let $l=\log n$ with $n$ large, and assume $L\le2l$, since otherwise the lower bound holds already.
    Set $m=\lfloor n/l^2\rfloor$ and let $n_1,n_0$ be the dimensions of $K_1,K_0$, chosen to differ by at most one.
    Take
    $$
        a_j=\frac j{m+1}\qquad(1\le j\le m)
    $$
    and write $\Xi=\diag(\xi_1,\dots,\xi_m)$.

    Replace $a_j$ by zero in $A$ to obtain $B$.
    Exchanging coordinate $j$ with any coordinate of $K_0$ preserves $\theta_B$.
    Since $\|B-S\|_1\le m$ and $Q(\theta_S)=S$, \eqref{eq:diag} shows that the $j$-th entry of $Q(\theta_B)$ is one with probability at most $Lm/n_0$.
    Comparing $A$ with $B$ and repeating the argument with $a_j$ replaced by one gives
    $$
        \Pr(\xi_j=1)\le L(a_j+m/n_0),\qquad
        \Pr(\xi_j=0)\le L(1-a_j+m/n_1).
    $$
    Thus the list read from the left and from the right satisfies the two block conditions of Lemma \ref{lem:bits}.

    Let $\Theta_{ij}=1/(i-j)$ for odd $i-j$ and zero otherwise on $K$.
    This matrix is skew-adjoint.
    For odd $i-j$ the entries of $[\Theta,A]$ are $-1/(m+1)$.
    The two blocks between odd and even indices are mutually adjoint and have rank one, so
    $$
        \|[\Theta,A]\|_1=\frac{2\sqrt{\lceil m/2\rceil\lfloor m/2\rfloor}}{m+1}\le1 .
    $$
    For each outcome let $q$ be as in Lemma \ref{lem:bits}.
    By Lemma \ref{lem:match} and the partial permutation argument of Lemma \ref{lem:comm},
    $$
        \|[\Theta,\Xi]\|_1\ge2\sum_{j=1}^q\frac1{2j-1} .
    $$
    Combining Lemmas \ref{lem:rotation} and \ref{lem:bits} gives
    $$
        L\ge\E\|[\Theta,\Xi]\|_1\ge\log(m/l)-O(1)
        =\log n-3\log\log n-O(1).
    $$
\end{proof}

If only the \emph{law} of the output depends on the input mean, \eqref{eq:commute} still holds.
Indeed, for each $\mu$ the output at $\theta_{A_\mu}$ commutes with $A_\mu$ by equivariance under conjugation by $\exp(iA_\mu)$.
This property passes to $Q(\mu)$ by equality in law.

For unrestricted rules, the measures in \eqref{eq:lift} need not be invariant under the sign changes in their respective eigenbases.
The compressed outputs need no longer be diagonal projections, so the finite-set argument in Lemma \ref{lem:rotation} does not apply.
It remains open whether $\Lambda(n)/\log n$ converges, and to which value in $[2/\pi,1]$.

\end{document}